\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Dimension and the absolutely continuous gradient in BV},
 pdfauthor={AI-generated research draft}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\M}{\mathcal M}
\newcommand{\av}{\mathop{\mathrm{av}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\grad}{\nabla^{a}}
\newcommand{\sph}{S^{n-1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\at}{\mathrm{at}}
\newcommand{\id}{\operatorname{Id}}

\title[Dimension and the absolutely continuous gradient in BV]
{Dimension and the absolutely continuous gradient in $\BV$}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{22 December 2026}
\subjclass[2020]{Primary 46E35, 46B20. Secondary 26B30, 42B15, 60G42}
\keywords{Functions of bounded variation, complemented subspace,
Banach space isomorphism, rank one theorem, martingale inequality}

\begin{document}
\begin{abstract}
We show that $\BV(\R^n)$ is isomorphic to a complemented subspace of
$\BV(\R^m)$ if and only if $n\le m$. For $n\ge2$ it suffices that the
inclusion of $W^{1,1}(\R^n)$ into $\BV(\R^n)$ factor through $\BV(\R^m)$.
In any such real factorization the absolutely continuous gradients of
the first operator span at least $n$ dimensions on a set of positive
Lebesgue measure. On suitable one-dimensional families of primitives
they recover a complemented copy of $L^1$. The proof uses projections
of signed measures onto lines, a martingale argument for oscillatory
tests and Alberti's rank one theorem.
\end{abstract}
\maketitle

\section{Introduction}

Put $X_d=W^{1,1}(\R^d)$ and $B_d=\BV(\R^d)$. Thus $B_d$ consists of
the $L^1$ functions whose distributional gradient is a finite vector
measure, and
\[
 \|f\|_{B_d}=\|f\|_1+|Df|(\R^d),\qquad
 Df=\grad f\,dx+D^s f,\qquad D^s f\perp dx.
\]
We use the Euclidean norm on vectors. Write $\iota_d:X_d\to B_d$ for
the isometric inclusion. All spaces and operators are real unless
otherwise specified.

\begin{theorem}\label{main}
Let $n,m\ge1$. The following are equivalent.
\begin{enumerate}
\item $n\le m$.
\item $B_n$ is isomorphic to a complemented subspace of $B_m$.
\item There exist bounded operators $J:X_n\to B_m$ and $P:B_m\to B_n$
with $PJ=\iota_n$.
\end{enumerate}
The equivalences hold also over the complex field. In particular
$B_n\simeq B_m$ if and only if $n=m$.
\end{theorem}

For $m>n$, take a real $\eta\in C_c^\infty(\R^{m-n})$ of integral one.
The operators
\[
 f\longmapsto f(x)\eta(z),\qquad
 g\longmapsto\int_{\R^{m-n}}g(x,z)\,dz
\]
give (2). The two parts of the gradient of the product are
$Df\otimes\eta\,dz$ and $f\,dx\otimes\nabla\eta\,dz$. The gradient of
the integral is the pushforward of $D_xg$ under $(x,z)\mapsto x$,
as is seen by testing with cutoffs in $z$ tending boundedly to one.
The composition on $B_n$ is the identity. For $n=m$ take the identity,
and (2) implies (3) by restriction. The issue is the converse when
$n\ge2$.

The corresponding obstruction for complemented embeddings between
Sobolev spaces is given in Hamad's preprint \cite[Theorem~1.1]{H}.
Its hypotheses do not apply to (3). There is no assumption that
$J(X_n)\subset X_m$, and $P$ may act on the singular part of the
derivative. In fact for $d\ge2$ no separable subspace of $B_d$
containing $X_d$ is complemented in $B_d$
\cite[Proposition~5.4]{FJP}.

We use the idea of testing a localized composition on modulated
functions from \cite[Sections~2 and~3]{H}. We give a separate proof
of the facts about these tests needed here. First, we allow an arbitrary
number of independent phases. A dyadic martingale inequality then
gives linearity in the direction of oscillation. Second, we construct
a scalar measure for the composition and study its one-dimensional
projections. A finite number of projections gives atomicity, and one
more generic projection detects the individual masses. This avoids
constructing a family of measures on the full source for the first
operator. Finally, the simultaneous singular derivatives of its
separable range lie in a measurable field of lines. We show that
the scalar measure gives this part zero mass.

Here is a more precise statement. For $J:X_n\to B_m$ choose a dense
sequence $(f_j)$ in $X_n$ and set
\begin{equation}\label{rankset}
 V_J(y)=\spn\{\grad Jf_j(y):j\ge1\},\qquad
 G_J=\{y:\dim V_J(y)\ge n\}.
\end{equation}
These spaces are defined up to Lebesgue null sets, independently of
the sequence. Indeed, convergence in $X_n$ gives $L^1$ convergence of
the densities and hence pointwise convergence along a subsequence.
Apply this to each member of another dense sequence in both directions.

\begin{theorem}\label{regular}
Let $n\ge2$ and let $P J=\iota_n$ as in Theorem~\ref{main} over the
reals. Then $G_J$ has positive Lebesgue measure. More precisely, for
each $0\ne h\in C_c^\infty(\R^n)$ and almost every $\theta\in\sph$,
there is a bounded measurable $E\subset\R$ of positive measure for
which the operator
\[
 L^1(E)\longrightarrow L^1(G_J;\R^m),\qquad
 a\longmapsto\left.\grad J\left(h(x)
       \int_{-\infty}^{\theta\cdot x}\widetilde a(t)\,dt\right)
                      \right|_{G_J}
\]
has a bounded left inverse. Here $\widetilde a$ denotes extension by
zero.
\end{theorem}

Let $K$ be a compact metric space and $V$ a finite-dimensional
Euclidean space. Denote the finite $V$-valued Borel measures on $K$
by $\M(K;V)$.
We use total variation and abbreviate $\M(K;\R)$ to $\M(K)$.
For $\gamma\in\M(K;V)$ put
$\gamma^\at=\sum_{t\in K}\gamma(\{t\})\delta_t$, with only nonzero
terms included. We use kernels defined up to null sets. Their
integrals against continuous functions are measurable, hence so are
their integrals against bounded Borel functions, by a monotone class
argument. The same applies to bounded jointly Borel integrands with
parameters. Variation is measurable by the dual formula with countable
dense continuous tests on open sets, followed by a monotone class
argument. In particular, atom masses are jointly measurable by taking
limits over shrinking balls. All measure spaces used as bases for
kernels below are finite Borel measures on standard Borel spaces.
We may pass to their completions and take Borel representatives.

\section{Oscillatory tests and linearity}

We use the following elementary kernel representation. We give the
argument to include arbitrary finite measures on the range side.

\begin{lemma}\label{kernel}
Let $U$ be a bounded open cube or interval, let $(Y,\nu)$ be as above,
and let $S:L^1(U)\to L^1(\nu;V)$ be bounded. There is a kernel
$K_y\in\M(\overline U;V)$ such that
\[
 Sa(y)=\int a\,dK_y,\qquad
 \int_Y |K_y|(B)\,d\nu(y)\le\|S\|\,|B\cap U|
\]
for every Borel $B\subset\overline U$. The equality holds almost
everywhere for each $a\in L^1(U)$.
\end{lemma}
\begin{proof}
Choose versions of $S\one_D$ consistent under subdivision on all
dyadic cells $D$ of $U$, off one null set. The sums
$\sum_D |S\one_D(y)|$ at successive levels increase and their
integrals are at most $\|S\|\,|U|$. At almost every $y$, dyadic
step approximations to continuous functions therefore give a bounded
linear map on $C(\overline U)$, represented coordinatewise by $K_y$.
The resulting functions agree with $Sa$ for continuous $a$ by
$L^1$ convergence. For $w\ge0$ continuous, testing against continuous
vector fields of norm at most $w$ gives
\[
 \int w\,d|K_y|\le\liminf_{l\to\infty}
      \sum_{D\text{ at level }l}(\sup_D w)|S\one_D(y)|.
\]
Fatou's lemma gives the desired bound first for $w$ and then for
Borel sets by regularity. This also extends the representation by
density and removes any dependence on representatives.
\end{proof}

For $R>0$ write $\av_R b=R^{-1}\int_R^{2R} b(r)\,dr$. We apply real
linear maps to complex tests by acting on real and imaginary parts
separately. Their norms increase by at most a factor two with the
usual complex Euclidean norms. Fix a bounded open cube $O\subset\R^n$
and a bounded operator
\[
 A:X_n\longrightarrow L^1(\nu;V).
\]
For a unit vector $\theta$ write $\pi_\theta x=\theta\cdot x$. Choose
$I=(-M,M)$ with $M>\sup_{x\in O}|x|$. Products with
$h\in C_c^\infty(O)$ defined on $O$ are extended by zero. Define
\begin{equation}\label{primitive}
 S_{\theta,h}a=A\left(h(x)\int_{-M}^{\pi_\theta x}a(t)\,dt\right),
 \qquad a\in L^1(I).
\end{equation}
This map is bounded. The primitive has supremum norm at most
$\|a\|_1$, and Fubini in coordinates with first axis $\theta$ gives
$\int_O |a(\pi_\theta x)|\,dx\le C_O\|a\|_1$. Approximation by smooth
functions justifies the derivative formula. Denote the kernel of
\eqref{primitive} by $K_{\theta,h,y}$.

Put $w_{r,\theta}(g)(x)=g(x)e^{ir\theta\cdot x}/(ir)$ for $r>0$.
For $f\in C^1(\overline I)$, integration by parts in the primitive
of $f(t)e^{irt}$ gives
\begin{equation}\label{line}
 A w_{r,\theta}(h(f\circ\pi_\theta))(y)
 =\int_{\overline I} f(t)e^{irt}\,dK_{\theta,h,y}(t)
      +O_{L^1(\nu)}(r^{-1}).
\end{equation}
Indeed, the difference between the primitive and $f(s)e^{irs}/(ir)$
is $O_f(r^{-1})$ in $W^{1,\infty}(I)$.

For any finite vector measure $K$ on $\overline I$ we have
\[
 \lim_{R\to\infty}\av_R
   \left|\int f(t)e^{irt}\,dK(t)\right|^2
       =\sum_t |f(t)K(\{t\})|^2 .
\]
Expand the square and use dominated convergence, since the average
of $e^{ir(t-s)}$ tends to $\one_{\{t=s\}}$. Consequently, for bounded
measurable $c$ on $Y$, Cauchy--Schwarz in $r$ and \eqref{line} give
\begin{equation}\label{Wiener}
 \limsup_{R\to\infty}\av_R\int_Y |c|\,
 |A w_{r,\theta}(h(f\circ\pi_\theta))|\,d\nu
 \le \int_Y |c(y)|\int |f|\,d|K_{\theta,h,y}^{\at}|\,d\nu(y).
\end{equation}
The dominating function for the kernel term is
$\|f\|_\infty |c(y)|\,|K_{\theta,h,y}|(\overline I)$.

\begin{proposition}\label{linear}
Let $\phi:Y\to\R^n$ be measurable and $h\in C_c^\infty(O)$.
There is an integrable field of linear maps $Q(y):\R^n\to V$ such
that for almost every $\theta\in\sph$,
\begin{equation}\label{atom}
 K_{\theta,h,y}(\{\theta\cdot\phi(y)\})=Q(y)\theta
       \quad\text{for $\nu$-almost every }y .
\end{equation}
The left side is zero outside the interval of the kernel.
Here and below almost every direction refers to surface measure.
\end{proposition}

\begin{proof}
Fix $c\in L^\infty(\nu;V)$ real and put, for $v\in\R^n$,
\[
 b(v)=\lim_{R\to\infty}\av_R\int_Y e^{-irv\cdot\phi(y)}
 c(y)\cdot A\left(\frac{h(x)e^{irv\cdot x}}{ir}\right)(y)\,d\nu(y).
\]
For $v=0$ the limit is zero. For $v\ne0$, writing $\theta=v/|v|$,
\eqref{line} and averaging at frequency $r|v|$ show that
\begin{equation}\label{b}
 b(v)=|v|\int_Y c(y)\cdot
 K_{\theta,h,y}(\{\theta\cdot\phi(y)\})\,d\nu(y).
\end{equation}
Thus $b$ is real and positively homogeneous. Replacing $v$ by $-v$
in the defining limit gives $-\overline{b(v)}$, so $b$ is odd.
The integral before averaging is continuous in $v$ by continuity of
the input in $X_n$ and dominated convergence against the fixed output
at the limiting $v$. Hence $b$ is Borel. The product rule gives
$|b(v)|\le C|v|$.

\smallskip
\noindent\emph{Independent phases.}
On $\T^N=(\R/2\pi\Z)^N$ use Haar probability measure. Choose arbitrary
$v_1,\ldots,v_N\in\R^n$ and write $v(k)=\sum_j k_j v_j$ for
$k\in\Z^N$. For every real trigonometric polynomial $F$ we claim
\begin{equation}\label{phase}
 \left\|\sum_k i b(v(k))\widehat F(k)e^{ik\cdot\beta}\right\|_1
 \le C\left\|\sum_{j=1}^N v_j\partial_j F\right\|_1 ,
\end{equation}
with $C$ independent of $N$ and the vectors. Put
$Lx=(v_1\cdot x,\ldots,v_N\cdot x)$ and
\[
 u_{r,\beta}(x)=r^{-1}h(x)F(\beta+rLx).
\]
Apply $A$ in $x$, translate the variable $\beta$ of the result by
$-rL\phi(y)$, pair with $c(y)$ and integrate over $Y$. The translation
is well defined using the finitely many Fourier coefficients of the
output. Its $L^1(d\beta\,d\nu)$ norm is unchanged. The resulting
scalar polynomial has $L^1$ norm bounded by
\[
 \|c\|_\infty\|A\|\left(
 \|h\|_1\left\|\sum_j v_j\partial_j F\right\|_1
       +r^{-1}\|h\|_{X_n}\|F\|_1\right).
\]
Indeed, integrate the product rule in $\beta$ first. After averaging
in $r$, its $k$th coefficient tends to
$i b(v(k))\widehat F(k)$. This proves \eqref{phase}.

\smallskip
\noindent\emph{Passage to martingales.}
We first prove linearity for continuous odd homogeneous $b$ satisfying
\eqref{phase}. Let $\epsilon_1,\ldots,\epsilon_N$ be independent
symmetric signs. For any real functions $a_j$ of the preceding signs,
\begin{equation}\label{mart}
 \E\left|\sum_j b(v_j)a_j\epsilon_j\right|
   \le C\E\left|\sum_j v_j a_j\epsilon_j\right|.
\end{equation}
To see this take real trigonometric polynomials $p_j$ in the first
$j-1$ variables and a real trigonometric polynomial $q$ of one
variable. In \eqref{phase} use the vectors $s^j v_j$ and
\[
 F_s(\beta)=\sum_{j=1}^N s^{-j}p_j(\beta_1,\ldots,\beta_{j-1})
                                          q(\beta_j),\qquad s>1 .
\]
On each mode of the $j$th summand the scalar multiplier, including
$s^{-j}$ and omitting $i$, satisfies
\[
 s^{-j}b\left(\sum_{l\le j}s^l k_lv_l\right)
 =b\left(k_jv_j+\sum_{l<j}s^{l-j}k_lv_l\right)
 \longrightarrow k_j b(v_j).
\]
The vector multiplier tends to $k_jv_j$. Passing to the limit in
the finite sums proves \eqref{mart} with $a_j\epsilon_j$ replaced by
$p_jq'(\beta_j)$. Realize the signs as
$\epsilon_j=\operatorname{sgn}(\sin\beta_j)$. Approximate each
$a_j$ and the one-variable sign by their Fej\'er means, which are
uniformly bounded and converge in $L^1$. The means of the sign have
integral zero, hence are derivatives of periodic polynomials.
This gives \eqref{mart}.

\smallskip
\noindent\emph{An envelope argument.}
For $z=(x,t)\in\R^n\times\R$ put
\[
 B(z)=\inf \E\left[
 C\left|x+\sum_j v_ja_j\epsilon_j\right|
       -\left|t+\sum_j b(v_j)a_j\epsilon_j\right|\right],
\]
where the infimum is over the finite systems in \eqref{mart},
including the empty one. By \eqref{mart} this expression is bounded
below by $-C|x|-|t|$. The function $B$ is Lipschitz, even and
positively homogeneous. It is convex along each $d=(v,b(v))$.
Indeed, prepend a split $z\pm sd$ with equal probabilities and then
use two near minimizers on the two branches. The vector lists can be
concatenated, setting the coefficients of the unused list to zero
on each branch. This gives midpoint convexity, hence convexity.

For clarity we include the supporting-functional argument at zero
for this special case of directional convexity, cf.~\cite{KK}.
If the directions span $\R^{n+1}$, choose a basis among them. For
each basis direction $d$, successively replace the current function
$H$, initially $B$, by
\[
 H_d(z)=\lim_{s\to\infty}\big(H(z+sd)-sH(d)\big).
\]
The bracket is nonincreasing by convexity along $d$ and the limiting
slope $H(d)$ at infinity. It is bounded below by
$-\operatorname{Lip}(H)|z|$. Thus $H_d\le H$, and $H_d$ retains
positive homogeneity, the Lipschitz bound and convexity along the
basis directions. It satisfies
$H_d(z+td)=H_d(z)+tH(d)$ for all real $t$ and retains the constant
slopes already obtained along earlier directions. We end with a
linear functional below $B$. Evenness now gives $B\ge0$, contradicting
$B(0,1)\le-1$. The span is therefore proper. Since the directions
project onto $\R^n$, their span is the graph of a linear functional.
This proves linearity of $b$ in the continuous case.

\smallskip
\noindent\emph{Removal of continuity and recovery of the field.}
Let $G$ be a random $n\times n$ matrix with a smooth compactly
supported density depending only on its Euclidean matrix norm.
For $\delta>0$ put
$b_\delta(v)=\E b((\id+\delta G)v)$. These functions are continuous,
odd and homogeneous. Indeed, for $v\ne0$ the law of $Gv$ is that of
$|v|Ge_1$, with $Ge_1$ having a smooth compactly supported density.
At zero use the linear growth bound. Averaging \eqref{phase} with
the transformed vectors proves the same inequality for $b_\delta$
with constant $C\E\|\id+\delta G\|$. Thus each $b_\delta$ is linear.
At every nonzero Lebesgue point of $b$ it tends to $b$ as
$\delta\downarrow0$. The linear functionals are uniformly bounded
for $0<\delta<1$. A convergent subsequence and polar coordinates show
that $b$ agrees with a linear functional almost everywhere on $\sph$.

Apply this conclusion to a countable family of bounded tests $c$
separating $L^1(\nu;V)$, for instance indicators of a generating
algebra times coordinate vectors. Choose a basis of unit directions
in the common full measure set and define $Q(y)$ on that basis by
the left side of \eqref{atom}. Its entries are integrable by
Lemma~\ref{kernel}. Formula \eqref{b} and separation give
\eqref{atom} for each direction in the same full measure set.
No simultaneous choice of kernels in the direction is required.
\end{proof}

\section{Localized compositions}

Assume $n\ge2$ and let $J:X_n\to B_m$ and $P:B_m\to B_n$ be any
bounded real operators. In this section we do not assume $PJ=\iota_n$.
Write $Y=\R^m$. Take a finite positive measure
\[
 \nu=w\,dy+\nu_s,\qquad w(y)=e^{-|y|},\qquad
 \nu_s=\sum_{j\ge1}\frac{2^{-j}|D^sJf_j|}{1+\|Jf_j\|_{B_m}}
\]
with $(f_j)$ as in \eqref{rankset}. By convergence in variation,
$DJf\ll\nu$ for every $f\in X_n$. Set $Af=d(DJf)/d\nu$ and
\[
 V(y)=\spn\{Af_j(y):j\ge1\},\qquad
 G=\{y:\dim V(y)\ge n\}.
\]
Thus $A:X_n\to L^1(\nu;\R^m)$ is bounded. The orthogonal projection
onto $V(y)$ is measurable by applying Gram--Schmidt to the countable
list, skipping dependent vectors. By density $Af(y)\in V(y)$ almost
everywhere for each $f$.

\begin{lemma}\label{alberti}
On the Lebesgue part of $\nu$, $V(y)=V_J(y)$ almost everywhere.
On the singular part $\dim V(y)\le1$ almost everywhere. In particular
$\nu|_G$ is absolutely continuous with respect to Lebesgue measure.
\end{lemma}
\begin{proof}
Off a null carrier of $\nu_s$, $Af_j=w^{-1}\grad Jf_j$ almost
everywhere. On the carrier, apply Alberti's rank one theorem
\cite[Corollary~4.6]{A} to the two-component function
$(Jf_j,Jf_k)$ and the singular measure $\nu_s$.
The two derivative rows with respect to $\nu_s$ are linearly dependent
almost everywhere. Intersecting over the countably many pairs proves
the assertion.
\end{proof}

Let $\mathcal C=C_c^\infty(Y)+\R\one$ and let $M_c$ denote multiplication
by $c\in\mathcal C$ on $B_m$. Put $T_c=PM_cJ$. For $h\in C_c^\infty(O)$
consider
\begin{equation}\label{test}
 a_{c,h}(r,\theta)=\int_{\R^n}e^{-ir\theta\cdot x}
             T_c(h e^{ir\pi_\theta})(x)\,dx .
\end{equation}

\begin{proposition}\label{transfer}
There is a kernel of finite signed measures $\lambda_y$ on $O$ such
that
\begin{equation}\label{marg}
 \int_Y |\lambda_y|(D)\,d\nu(y)\le 4\|P\|\|J\||D|
                    \qquad(D\subset O\text{ Borel}).
\end{equation}
For almost every $\theta$, for all $c\in\mathcal C$ and
$h\in C_c^\infty(O)$,
\begin{equation}\label{limit}
 \lim_{R\to\infty}\av_R a_{c,h}(r,\theta)
   =L(c,h)=\int_Y c(y)\int_O h\,d\lambda_y\,d\nu(y).
\end{equation}
Almost every $\lambda_y$ is purely atomic, and $\lambda_y=0$ for
$\nu$-almost every $y\notin G$.
\end{proposition}

\begin{proof}
\emph{The scalar limit.}
Let $u=w_{r,\theta}(h)$. Integration by parts gives
\begin{equation}\label{ibp}
 \theta\,a_{c,h}(r,\theta)
      =\int_{\R^n}e^{-ir\theta\cdot x}\,dD(T_c u)(x).
\end{equation}
One can first insert a smooth cutoff equal to one on a ball of
radius $l$ with gradient bounded by $C/l$, and then let $l\to\infty$.
For fixed $c$, choose a finite positive measure $\rho$ dominating
$D T_c(X_n)$ by the preceding separability argument. Apply
Proposition~\ref{linear} to $f\mapsto dD(T_c f)/d\rho$ with
$\phi(x)=x$. By \eqref{b}, \eqref{atom} and \eqref{ibp} the averaged
right side tends to $B\theta$ for almost every $\theta$, with
$B$ a fixed real matrix depending on $c,h$. Hence $B\theta$ is
parallel to $\theta$ almost everywhere and by continuity everywhere.
A linear map leaving every line invariant is a scalar multiple of
the identity. This proves existence of a real limit $L(c,h)$
independent of direction off a null set. Intersecting finitely many
sets of full measure proves bilinearity.

For fixed $\theta$, $u$ tends weakly to zero in $X_n$ as $r\to\infty$.
Indeed its value tends to zero in $L^1$, and its gradient differs from
$\theta h e^{ir\theta\cdot x}$ by $o_{L^1}(1)$. Test against bounded
functions and use the Riemann--Lebesgue lemma and Hahn--Banach on
the graph of the gradient. Thus $Ju\to0$ in $L^1_{\rm loc}(Y)$ by
local compactness for bounded sets of $\BV$ and uniqueness of weak
limits. For this compactness one can multiply by a cutoff and use
$\|v(\cdot+z)-v\|_1\le |z|\,|Dv|(Y)$ and the compactness criterion in
$L^1$. In fact $\|Ju\|_1\to0$ globally. Along any sequence of
frequencies tending to infinity, $Ju/w$ is weakly null in
$L^1(w\,dy)$, since division by $w$ is an isometry from $L^1(dy)$
onto this space. By the Dunford--Pettis theorem on the finite measure
space $(Y,w\,dy)$ the sequence is uniformly integrable. The sets
$\{|y|>l\}$ have $w\,dy$ measure tending to zero, so the $L^1(dy)$
tails of $Ju$ are uniformly small. This proves the claimed convergence.

The product rule and \eqref{ibp} give
\begin{align}
 |a_{c,h}(r,\theta)|
 &\le 2\|P\|\left(\int_Y |c|\,|Au|\,d\nu+
               \int_Y (|c|+|\nabla c|)|Ju|\,dy\right) \notag\\
 &\le 2\|P\|\int_Y |c|\,|Au|\,d\nu+o(1).
 \label{estimate}
\end{align}
Here the factor two allows for the complexification of $P$.
Using also the complexification of $J$ gives, for every $\theta$,
\begin{equation}\label{uniform}
 \limsup_{r\to\infty}|a_{c,h}(r,\theta)|
       \le 4\|P\|\|J\|\,\|c\|_\infty\|h\|_1 .
\end{equation}
Taking countable dense families in $\mathcal C$ for the supremum norm
and in $C_c^\infty(O)$ for the $L^1$ norm, and using \eqref{uniform}
on differences, gives a single set $\Theta$ of full surface measure
where the scalar limits hold for all $c,h$.

\smallskip
\noindent\emph{The kernel of the composition.}
Use the kernels in \eqref{primitive} for $Af=d(DJf)/d\nu$. For any
$\theta\in\Theta$, \eqref{estimate} and \eqref{Wiener} give
\begin{equation}\label{project}
 |L(c,h(f\circ\pi_\theta))|
 \le 2\|P\|\int_Y |c(y)|\int_{\overline I}|f|\,d|K^\at_{\theta,h,y}|
                                                       \,d\nu(y)
\end{equation}
for every smooth real $f$ on $\overline I$. We first use $f=1$.
For fixed $h$ the right side is the integral of $|c|$ against a
finite measure absolutely continuous with respect to $\nu$.
By density of smooth compactly supported functions in $L^1$ of this
measure and $L^1$ duality there is $z_h\in L^1(\nu)$ such that
$L(c,h)=\int c z_h\,d\nu$. This includes constant $c$ by the same
estimate. Uniqueness gives linearity in $h$, and \eqref{uniform}
gives $\|z_h\|_1\le 4\|P\|\|J\|\|h\|_1$ by testing with smooth
functions of supremum norm at most one. Apply Lemma~\ref{kernel}
to the extension of $h\mapsto z_h$ from $L^1(O)$ into $L^1(\nu)$.
This gives \eqref{marg} and \eqref{limit}, with no mass on $\partial O$.

\smallskip
\noindent\emph{Projections onto lines.}
Fix a countable family $\mathcal H\subset C_c^\infty(O)$ dense in
$C_0(O)$ for the supremum norm. For each fixed $\theta\in\Theta$,
\eqref{project} implies, for $\nu$-almost every $y$,
\begin{equation}\label{projdom}
 |(\pi_\theta)_\#(h\lambda_y)|
       \le 2\|P\|\,|K^\at_{\theta,h,y}|
                \qquad(h\in\mathcal H).
\end{equation}
Indeed, for each $h,f$ test first with all smooth $c$ to obtain the
pointwise bound for the integral against $f$. Intersect over
$\mathcal H$ and a countable uniformly dense set of smooth $f$ in
$C(\overline I)$, then use the variation formula. Any one additional
$h\in C_c^\infty(O)$ may be included.

For fixed $\theta,y$ as above, let $D_{\theta,y}$ be the union over
$h\in\mathcal H$ of the countable sets of atoms on the right of
\eqref{projdom}. For every $h\in\mathcal H$,
\[
 \int_{O\setminus\pi_\theta^{-1}(D_{\theta,y})}h\,d\lambda_y=0.
\]
Density shows that the restriction of the signed measure to this
complement is zero. This use of the weights $h$ prevents cancellation
in a projection. Choose $n$ linearly independent directions in
$\Theta$. The corresponding $n$ inverse images intersect in a
countable set because the map of their $n$ scalar projections is
injective. This proves pure atomicity.

For almost every $\theta$, $\pi_\theta$ separates all the atoms of
$\lambda_y$ for almost every $y$. Indeed, for fixed distinct $x,x'$
the perpendicular directions to $x-x'$ have surface measure zero.
Integrate the indicator of
$\{x\ne x',\ \theta\cdot(x-x')=0\}$ against
\[
 d\theta\,d\nu(y)\,
 \frac{d|\lambda_y|(x)\,d|\lambda_y|(x')}
      {(1+|\lambda_y|(O))^2},
\]
where $d\theta$ is normalized surface measure, and apply Tonelli.
For these directions in $\Theta$, \eqref{projdom} gives at every
atom $x$ of $\lambda_y$, for almost every $y$,
\begin{equation}\label{boundatom}
 |h(x)\lambda_y(\{x\})|
 \le 2\|P\|\,|K_{\theta,h,y}(\{\theta\cdot x\})|
                     \qquad(h\in\mathcal H).
\end{equation}

\smallskip
\noindent\emph{Rank on the atoms.}
We take all the atoms together, without having to order them.
Equip $Y\times O$ with the finite measure
\[
 d\tau(y,x)=d\nu(y)\,\frac{d|\lambda_y|(x)}{1+|\lambda_y|(O)} .
\]
The map $\widehat A f(y,x)=Af(y)$ into $L^1(\tau;\R^m)$ is bounded,
and in \eqref{primitive} we may use the kernel $K_{\theta,h,y}$
independent of $x$, since the $Y$-marginal is dominated by $\nu$.
Apply Proposition~\ref{linear} to $\widehat A$ with $\phi(y,x)=x$.
For each $h\in\mathcal H$ it gives a field $Q_h(y,x)$ such that for
almost every $\theta$,
\[
 K_{\theta,h,y}(\{\theta\cdot x\})=Q_h(y,x)\theta
                         \qquad\text{for $\tau$-almost every }(y,x).
\]
For fixed $\theta,h$, almost every $K_{\theta,h,y}$ takes its values
in $V(y)$. This follows by testing \eqref{primitive} on a countable
dense family of continuous functions and using $Af(y)\in V(y)$.
Choose a countable dense set of directions from the common full
measure set in the last display and \eqref{boundatom}, for all
$h\in\mathcal H$. Intersecting the resulting sets of full $\tau$
measure and using continuity of the linear maps gives, for every
$\theta\in\sph$ and $h\in\mathcal H$,
\[
 Q_h(y,x)\R^n\subset V(y),\qquad
 |h(x)\lambda_y(\{x\})|\le 2\|P\|\,|Q_h(y,x)\theta|.
\]
At $\tau$-almost every pair, $x$ is an atom and some $h$ does not
vanish at $x$. This $Q_h(y,x)$ is injective. Hence $\tau$ is carried
by $G\times O$, which proves the last assertion of the proposition.
\end{proof}

\section{Consequences for factorizations}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose $n>m$. Then $G$ is empty for every $J:X_n\to B_m$.
Proposition~\ref{transfer} with $c=1$ implies
\[
 \lim_{R\to\infty}\av_R\int_{\R^n}e^{-ir\theta\cdot x}
          PJ(h e^{ir\pi_\theta})(x)\,dx=0
\]
for almost every $\theta$. The same holds for any finite sum of
such compositions, by intersecting the full measure sets. For
$\iota_n$ the integral equals $\int h\,dx$ at every frequency.
Choosing $h$ with nonzero integral gives a contradiction.

If a complex factorization exists, restrict the input to real functions
and take real parts at the output. Write $Jf=J_1 f+iJ_2 f$ on real
inputs and $P_1 g=\operatorname{Re}Pg$, $P_2 g=\operatorname{Re}P(ig)$
on real $g$. Then $\iota_n=P_1J_1+P_2J_2$ over the reals, which was
just excluded. Together with the product construction in the
introduction this proves the theorem.
\end{proof}

To prove Theorem~\ref{regular} we record a consequence of a nonzero
atom in an $L^1$ operator kernel.

\begin{lemma}\label{fix}
Let $I$ be a bounded open interval and
$S:L^1(I)\to L^1(\nu;\R^m)$ a bounded real operator with kernel $K_y$
as in Lemma~\ref{kernel}. Suppose that $K_y$ has an atom for $y$ in
a set of positive $\nu$-measure. Then there is a measurable $E\subset I$
of positive measure such that $a\mapsto S\widetilde a$ on $L^1(E)$
admits a bounded left inverse.
\end{lemma}
\begin{proof}
It suffices to prove this for a scalar coordinate having the stated
property. With scalar notation we can write, on a measurable set
$F$ of positive measure,
\[
 K_y=b(y)\delta_{s(y)}+R_y,\qquad
 b(y)\ne0,\quad |R_y|(\{s(y)\})=0,\quad s(y)\in I
\]
with measurable choices. Indeed, the variation measures give zero
mass to the endpoints almost everywhere. For positive rationals $q$
take the first point where the cumulative mass of $|K_y|$ reaches
$q$ when $q<|K_y|(I)$. These quantiles are measurable by rational
cuts and include every atom, since each jump contains a rational in
its interior. Select the first quantile in a fixed enumeration with
a nonzero atom. The formula for $b$ is then $K_y(\{s(y)\})$.

Divide $I$ into successively finer nested dyadic cells and denote the
cell of $s$ at level $l$ by $D_l(s)$. By dominated convergence
\[
 \int_F |R_y|(D_l(s(y)))\,d\nu(y)\longrightarrow0 .
\]
Hence at some level there is a cell $D$ such that, writing
$F_D=\{y\in F:s(y)\in D\}$,
\[
 \int_{F_D}|R_y|(D)\,d\nu(y)
       <\tfrac14\int_{F_D}|b(y)|\,d\nu(y).
\]
On $D$ define $\alpha=s_\#(\one_{F_D}|b|\nu)$ and
$\beta(B)=\int_{F_D}|R_y|(B)\,d\nu(y)$ for $B\subset D$.
Both have bounded densities with respect to $dt$ by Lemma~\ref{kernel}.
Since $\beta(D)<\alpha(D)/4$, there is $E\subset D$ of positive
Lebesgue measure on which $d\alpha/dt$ is bounded below by some
$\kappa>0$ and $d\beta/dt\le\frac12\,d\alpha/dt$.

Define $U:L^1(\nu)\to L^1(E,\alpha)$ by
\[
 Uv=\left.\frac{d\,s_\#(\one_{F_D}\operatorname{sgn}(b)v\nu)}
                  {d\alpha}\right|_E .
\]
The pushforward is absolutely continuous with respect to $\alpha$
since $b\ne0$ on $F_D$, and $\|U\|\le1$. For $a\in L^1(E,\alpha)$
the atom gives $a$ after applying $U$, and
\[
 \|US\widetilde a-a\|_{L^1(E,\alpha)}
       \le\int_E|a|\,d\beta\le\tfrac12\|a\|_{L^1(E,\alpha)}.
\]
Thus $a\mapsto US\widetilde a$ is invertible by the Neumann series.
The two $L^1$ norms on $E$ are equivalent, so composing $U$ with
this inverse proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{regular}]
Choose $O$ containing $\supp h$. Since $PJ=\iota_n$, \eqref{limit}
with $c=1$ gives the identity of measures
\[
 \int_G \lambda_y\,d\nu(y)=dx|_O ,
\]
where the integral is understood against continuous tests. Thus
$\nu(G)>0$. Lemma~\ref{alberti} implies $|G_J|>0$.
Moreover $h\lambda_y\ne0$ for a set of positive $\nu$-measure in
$G$, since its integral is $h\,dx$. For almost every $\theta$ the
projection separates the atoms for almost every $y$, and
\eqref{projdom} holds with the prescribed $h$ included.
Consequently $K_{\theta,h,y}$ has an atom on a set of positive
$\nu$-measure in $G$. Apply Lemma~\ref{fix} to \eqref{primitive}
restricted on the output side to $G$. On this set multiplication
by $w$ identifies $L^1(\nu|_G;\R^m)$ isometrically with
$L^1(G_J,dy;\R^m)$ up to null sets, and carries $Af$ to $\grad Jf$.
This proves the assertion.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.

\end{document}